\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[letterpaper,hmargin=1in,top=.86in,bottom=.93in]{geometry}
\usepackage{xcolor,needspace,graphicx}
\definecolor{linkblue}{HTML}{174E83}
\usepackage[colorlinks,allcolors=linkblue,breaklinks=true]{hyperref}
\hypersetup{pdftitle={One lighter label in Letac's dice problem},pdfauthor={twinheterodox}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\units}{\mathcal U}
\newcommand{\coef}[1]{[x^{#1}]}
\newcommand{\eqn}[1]{\eqref{eq:#1}}
\title{\bfseries\LARGE One lighter label in Letac's dice problem}
\author{twinheterodox\\[-1pt]\small Prepared with Codex}
\date{December 17, 2026}
\begin{document}
\maketitle
\begin{abstract}
Letac asked whether two independent finite integer-valued dice must both be fair if all attainable sums are equally likely. We prove that uniformity is impossible when the most likely labels on one die form an arithmetic progression of any length and there is just one less likely label. In any counterexample with one lighter label, we prove that the most likely labels must be symmetric, with at least two on either side of the lighter label. The other die would need at least 303 labels, including at least 301 below its maximum probability. These lighter labels would carry at least eleven distinct probabilities.
\end{abstract}

\section{Can a second die make the sums uniform?}

A die has 101 equally likely labels
\[
                 0,10,20,\ldots,1000
\]
and one more label, \(37\), which is less likely. Can we design a second die so that, on rolling the two independently, every attainable total is equally likely? We can choose any finite set of integer labels for the second die and assign them any positive probabilities. We can even choose how much less likely \(37\) is.

\begin{theorem}\label{thm:progression}
If the most likely labels on one die form an arithmetic progression and there is exactly one less likely label, no independent second die can make the sum uniform on its support.
\end{theorem}

Around 1969 Letac asked whether uniformity of the sum forces both dice to be fair \cite[\S1]{ghidelli}. Throughout, the two dice are independent random variables with finite integer supports. The labels of a die are the distinct integers it can take. A die is fair if all its labels are equally likely. Gaps in the set of attainable totals are allowed, and we place no bound on how many pairs of labels can give the same total.

What if we change the spacing of the 101 labels? Divide each probability by the largest probability on its own die. Call the result a \emph{weight} and a label of weight one a \emph{unit}. Write \(a\) for the weight of the single lighter label, so \(0<a<1\).

\begin{theorem}\label{thm:structure}
Suppose that one die has exactly one lighter label and that the sum is uniform on its support. The units are symmetric about the midpoint of that die's range. The first and last gaps between consecutive units are minimal. No consecutive gap equals a difference between nonconsecutive units. The weight \(a\) is an algebraic integer of degree \(d\ge5\) whose monic minimal polynomial begins
\[
                  X^d-X^{d-1}+X^{d-2}-X^{d-3}+\cdots .
\]
\end{theorem}

\begin{theorem}\label{thm:end}
Under the hypotheses of Theorem~\ref{thm:structure}, there are at least two units on each side of the lighter label.
\end{theorem}

\Needspace{11\baselineskip}
For instance, the units \(0,9,20,29\) are symmetric. Their gaps \(9,11,9\) differ from both nonconsecutive distances \(20,29\). Yet Theorem~\ref{thm:end} excludes a lighter label at \(8\).
\begin{center}
\includegraphics[width=.82\linewidth]{paper/gaps.pdf}
\end{center}
Looking only at small totals can be misleading. For \emph{every} \(0<a\le1/2\), a second die can make all attainable totals through \(37=29+8\) equally likely. By then we have tested the sum of the lighter position with every unit. We give the weights in Section~\ref{sec:example}.

Even if the first die has only five labels, its partner would need hundreds.

\begin{corollary}\label{cor:partner}
Under the hypotheses of Theorem~\ref{thm:structure}, the second die has at least 303 labels. At least 301 have probability strictly below the maximum, and these labels carry at least eleven distinct probabilities.
\end{corollary}

\subsection{Earlier bounds and the remaining question}

With two units there are three labels. Ghidelli \cite[Theorem~1.2]{ghidelli} treated the labels \(0,2,5\). Baravelli \cite[Theorem~1]{baravelli} proved the full three-label case, which we use here. Long \cite{long-four} proved the case of three equally spaced units by a computer-assisted argument. For \(q\ge3\) equally spaced units with the lighter label in the first gap, his further analysis gives \(a<1/q\) \cite{long-rows}. For \(q\ge3\) we exclude every placement of the lighter label without computation.

When the first die has one lighter label, our earlier result \cite[Theorem~2]{eight} requires at least eight submaximal labels on the second die. Long \cite[\S4]{long-two} showed that they must carry at least four distinct probabilities. The degree bound in Theorem~\ref{thm:structure} raises this count to eight by our earlier coefficient argument \cite[\S3]{values}. Using the spacing in Theorem~\ref{thm:end}, we obtain eleven in Section~\ref{sec:values}. To count labels we use two arguments. At high degree we read coefficients from both ends. At lower degrees symmetry lets us bound the number of lighter labels from below by the total weight of the second die.

Irregular spacing remains open. In the smallest configuration left by the three theorems, the four units have gaps \(r,g,r\) with \(g>r\). The lighter label lies off centre in the middle gap.

\subsection{How the proof works}

Encode each label by a power of \(x\) and its weight by the coefficient. Uniformity makes the product \(C\) of the two polynomials \emph{binary}, meaning that every coefficient is zero or one. Following Baravelli \cite[\S\S1--3]{baravelli}, we reverse an integer divisor of \(C\) to obtain a second binary polynomial \(J\). Each coefficient can change by at most one.

If the pattern of units differs at the two ends, reversal multiplies the first difference by \(d\). This forces symmetry. We can then add the inequalities at a whole translate of the unit set by extracting a single coefficient. Two such sums, together with a comparison from the opposite end, give the three specified coefficients of the minimal polynomial.

The coefficients of the minimal polynomial cannot keep alternating between \(1\) and \(-1\) through the term in \(X\). The first departure from this pattern changes the comparison of \(C\) and \(J\) at two totals separated by the first gap between units. For an arithmetic progression, subtraction cancels all the inner terms. For a lighter label in an end gap, we count how many of these terms can change in the required direction. The key restriction is that two decreases in a certain range would each require a contribution greater than \(1/2\) at the same total.

\section{What the unit positions force}\label{sec:units}

\subsection{A total with no room left}

Translate the least label of each die to zero. Independence makes the weight of a pair the product of its weights. This divides the probability of every total by the same number. The least total has a single representation, so its weight is at most one. A pair of units gives some total weight at least one. Under uniformity every attainable total must therefore have weight one. Both extreme labels of each die are units, since the greatest total also has a single representation.

Write \(\units\) for the unit positions on the first die, \(m=\max\units\) and \(t\) for its lighter label. With \(b_i\) the weight at \(i\) on the second die, we have
\[
 U=\sum_{u\in\units}x^u,\qquad A=U+a x^t,\qquad B=\sum_i b_i x^i,\qquad C=AB.
\]
In particular \(0<t<m\), \(b_0=1\) and \(0\le b_i\le1\). We use subscripts for coefficients, with \(c_i=\coef{i}C\), and set missing coefficients, including those of negative index, equal to zero. Our basic constraint is
\begin{equation}\label{eq:full}
        c_i=\sum_{u\in\units} b_{i-u}+a b_{i-t}\in\{0,1\}.
\end{equation}
Conversely, if \(A\) and \(B\) have nonnegative coefficients and \(AB\) is nonzero and binary, normalizing \(A\) and \(B\) at one gives dice with uniform sum.

We call a total \emph{full} once the contributions already specified add to one. For instance, each \(v\in\units\) is full from the pair \((v,0)\). Thus
\begin{equation}\label{eq:zero}
   b_{v-u}=0\quad(u,v\in\units,\ v>u),\qquad b_{v-t}=0\quad(v\in\units).
\end{equation}
Successive use of \eqn{full} gives integral, hence binary, \(b_i\) below \(t\). At total \(t\) the lighter label already contributes \(a>0\). Each \(b_{t-u}\) for a positive unit \(u\) is binary and must therefore vanish. This leaves \(b_t=1-a\). If \(m=2t\), the full total \(m\) also receives \(a b_t>0\). We may therefore reflect both dice in the midpoints of their respective ranges to arrange
\[
                   s=m-t>t,\qquad \delta=s-t>0.
\]
From now on we assume at least three units. Two units would give a trinomial \(A\), which Baravelli's theorem \cite[Theorem~1]{baravelli} forces to be binary. Both factors here are monic and nonnegative, as his theorem requires.

\subsection{Reversing an integer divisor}

The lighter weight need not be rational. Reversing just \(A\) would move its lighter term from \(t\) to \(s\), but we could lose binarity. We need a reversal that keeps the coefficients integral. Baravelli's construction \cite[\S\S1--2]{baravelli} reverses the product of all conjugates of \(A\).

Every root of \(A\) is an algebraic integer since \(C\) is monic and integral. So \(a\), a coefficient of the monic polynomial \(A\), is an algebraic integer. As \(0<a<1\), its degree \(d\) is at least two. Let \(a_1=a,a_2,\ldots,a_d\) be its conjugates, and put
\[
 G(z)=\prod_{\nu=1}^d(1+a_\nu z)=\sum_{j=0}^d e_j z^j,\qquad
 N=\prod_{\nu=1}^d(U+a_\nu x^t)=U^dG(x^t/U).
\]
Thus \(e_0=1\), the \(e_j\) are integers and the minimal polynomial of \(a\) is
\(\sum_{j=0}^d(-1)^j e_j X^{d-j}\). In particular \(e_d\ne0\).

Monic division of \(C\) by \(A\) gives \(B\in\Q(a)[x]\). Conjugating \(AB=C\) shows that every conjugate factor divides \(C\). Two different factors have difference a nonzero multiple of \(x^t\), and both have constant term one. They are relatively prime. Thus \(N\) divides \(C\), and monic division gives \(H=C/N\in\Z[x]\).

For a polynomial \(P\) write \(P^*=x^{\deg P}P(1/x)\). Define
\[
                             J=N^* H .
\]
Why does \(J\) still have binary coefficients? The reversal argument of Filaseta \cite[Lemma~3]{filaseta}, used here as in \cite[\S1]{baravelli}, preserves two sums. Evaluation at one gives \(J(1)=C(1)\). Also \(JJ^*=CC^*\), whose middle coefficient gives equality of the sums of squares. For \(C\) the sum of squares equals the sum of coefficients. Therefore
\[
                         \sum_i J_i(J_i-1)=0.
\]
Each summand is nonnegative because \(J_i\) is an integer. This proves binarity.

\subsection{Recovering the unit pattern}

The product of the \(d\) conjugates contains the term \(U^d\). To see the effect at the first place where the two ends disagree, we need to transfer the zeros in \eqn{zero} from \(B\) to the integer polynomial \(U^{d-1}H\).

We adapt the coordinate calculation of Baravelli \cite[\S2]{baravelli} by retaining all \(d\) coordinates of \(B\). Divide \(G(z)\) by \(1+az\). The coefficients of the quotient are
\[
       q_j=\sum_{h=0}^j e_{j-h}(-a)^h,\qquad 0\le j<d .
\]
For instance, \(q_0=1\) and \(q_1=e_1-a\). In the power basis of \(\Q(a)\) these elements form a triangular array with diagonal entries \((-1)^j\), so they too form a basis. Dividing \(N H\) by \(A\) now gives
\begin{equation}\label{eq:coords}
       B=\sum_{j=0}^{d-1}q_j P_j,\qquad
       P_j=x^{jt}U^{d-1-j}H\in\Z[x].
\end{equation}
Thus if \(b_i=0\), all the \(\coef{i}P_j\) vanish. If \(b_i=1\), only \(\coef{i}P_0=1\) survives.

\begin{lemma}\label{lem:symmetry}
The unit polynomial satisfies \(U^*=U\).
\end{lemma}
\begin{proof}
Suppose the first different coefficient occurs at \(\ell\). Then \(\ell\le m/2<s\). In \(N^*\) every term involving a lighter position starts at or beyond \(s\). Hence, through degree \(\ell\),
\[
        J=(U^*)^d H=(U^*/U)^d\, UP_0 .
\]
Here and below we expand quotients at zero. All denominators in these expansions have constant term one.

For each earlier unit \(u<\ell\) we have \(b_{\ell-u}=0\). Indeed, if \(\ell\) is a unit, use \eqn{zero} directly. Otherwise \(m-\ell\) is a unit, and so is \(m-u\) by agreement before \(\ell\). Their difference is again \(\ell-u\). By \eqn{coords} this gives \(\coef{\ell}UP_0=U_\ell\), the only possible contribution coming from \(P_0(0)=1\).

Finally \(U^*/U\) first differs from one by \((U^*_\ell-U_\ell)x^\ell\). Raising to the \(d\)th power multiplies that coefficient by \(d\). We obtain
\[
                      J_\ell=U_\ell+d(U^*_\ell-U_\ell).
\]
This is \(d\) or \(1-d\), both impossible for a binary coefficient.
\end{proof}

\subsection{A forced chain of contributions}

List the units as \(0=u_0<u_1<\cdots<u_p=m\), and let \(r=u_1\). Consider the totals \(t+u_i\). The pair \((u_i,t)\) supplies \(1-a\) at each. At the first total the lighter label supplies the missing \(a\). At all the others it supplies zero, since \(b_{u_i}=0\) for \(i>0\). Where can the missing \(a\) come from?

\begin{lemma}\label{lem:chain}
For \(i>j\) we have
\begin{equation}\label{eq:chain}
 b_{t+u_i-u_j}=
 \begin{cases}
    a & i=j+1,\\
    0 & i\ge j+2 .
 \end{cases}
\end{equation}
In particular, a consecutive gap cannot occur as a nonconsecutive difference. The first gap \(r\) is a smallest gap.
\end{lemma}
\begin{proof}
Make a matrix \(M_{ij}=b_{t+u_i-u_j}\), recording the contribution of unit \(u_j\) at total \(t+u_i\). Above the diagonal every entry is binary, being taken below \(t\). It must be zero because the diagonal already supplies \(1-a>0\). Remove the diagonal. The remaining row sums are \(0,a,\ldots,a\). For four units this leaves
\[
 \begin{array}{c|cccc|c}
     &0&1&2&3&\text{sum}\\ \hline
   0 &-&0&0&0&0\\
   1 &\ast&-&0&0&a\\
   2 &\ast&\ast&-&0&a\\
   3 &\ast&\ast&\ast&-&a\\ \hline
   \text{sum}&a&a&a&0&
 \end{array}
\]
The column sums follow by reflection. Indeed \(u_{p-j}=m-u_j\) by Lemma~\ref{lem:symmetry}, so \(M_{ij}=M_{p-j,p-i}\). For any number of units, row 1 must put all of \(a\) in column 0. This exhausts column 0, forcing row 2 to put its \(a\) in column 1. Continuing gives \eqn{chain}. Equal differences must give equal entries, proving the gap restriction.

If some gap \(g\) were smaller than \(r\), then \(b_{t+g}=a\) and \(b_g=0\) by \eqn{zero}. At total \(t+g\) the lighter label contributes zero, and every positive unit samples a binary coefficient below \(t\). These integers cannot complete \(a\) to one.
\end{proof}

\section{The first two coefficients}\label{sec:first}

By symmetry \(N^*=U^dG(x^s/U)\). Set \(F=1/G\), expanded at zero. The exact comparison of our two binary polynomials is
\begin{equation}\label{eq:ratio}
     J=C F(x^t/U)G(x^s/U).
\end{equation}
A new coefficient \(e_j\) first affects the forward factor \(F(x^t/U)\) at \(jt\), and the reversed factor \(G(x^s/U)\) only later, at \(js\). This separation gives the first coefficient \(e_1\). To reach \(e_2\) we will use all the totals \(t+u\) at once.

\subsection{Two useful sets of coefficients}

At multiples of \(t\) we know that
\begin{equation}\label{eq:ones}
        b_{ht}>0,\qquad c_{ht+u}=1
        \quad(0\le h<d,\ u\in\units).
\end{equation}
As in Baravelli \cite[\S2]{baravelli}, \(\coef{ht}P_h=1\) since \(U(0)=H(0)=1\). Thus \eqn{coords} gives \(b_{ht}\ne0\), and positivity gives the second assertion by \eqn{full}.

Going backwards from the first positive unit \(r\), we have
\begin{equation}\label{eq:zeros}
                    c_{r-jt}=0\qquad(j\ge1).
\end{equation}
Start with \(b_{r-t}=0\) from \eqn{zero}. Whenever \(i<r\) and \(b_i=0\), we have \(c_i=a b_{i-t}<1\), forcing both \(c_i\) and \(b_{i-t}\) to vanish. Iterating proves \eqn{zeros}. In particular \(r\) is not a multiple of \(t\). Symmetry and the presence of at least three units give \(r\le m/2<s\).

\begin{lemma}\label{lem:trace}
We have \(e_1=1\) and \(d\ge3\).
\end{lemma}
\begin{proof}
At degree \(t\), \eqn{ratio} gives \(J_t=1-e_1\), so \(e_1\in\{0,1\}\). If \(e_1=0\), let \(k\) be the first index with \(2\le k<d\) and \(e_k\ne0\). Such an index exists, since otherwise the minimal polynomial at \(a\) would give \(|e_d|=a^d<1\). Now \(F(z)\) starts with \(1-e_k z^k\), so \(J_{kt}=1-e_k\) by \eqn{ones}. This forces \(e_k=1\).

Move on by \(r\) positions. The coefficient of \(x^r\) in \(C/U^k\) is \(c_r-kc_0=1-k\) because the first positive term of \(U\) is \(x^r\). Thus the same term of \(F\) that just subtracted one now adds \(k-1\). More precisely,
\[
                     J_{kt+r}=1-(1-k)+c_{r-k\delta}.
\]
To check the formula, later terms of \(F\) use coefficients of \(C/U^j\) at indices \(r-(j-k)t<r\). These vanish by \eqn{zeros}. The \(k\)th term of \(G\) uses index \(r-k\delta<r\), and all later terms start too late since \(s>r\). Mixed terms start at \(kt+ks>kt+r\). The displayed coefficient is at least two, a contradiction. So \(e_1=1\). If \(d=2\), we would have the integer \(e_2=a-a^2\) strictly between zero and one.
\end{proof}

\subsection{Adding the inequalities at a translate of the units}

The key consequence of symmetry is the identity
\begin{equation}\label{eq:sum}
            \sum_{u\in\units} L_{v+u}=\coef{m+v} UL
\end{equation}
for any polynomial \(L\). Indeed the coefficient on the right adds \(L_{v+m-u}\), and reflection permutes the units. At every total \(t+u\) we already have \(c_{t+u}=1\), so \(J-C\) can only decrease the weight there. But this change combines two effects. We removed the lighter terms from the original product of conjugates and put in their reversals. We want to sum only the second effect.

The common part of the two products is \(U^dH=UP_0\). To subtract it from \(C\), take the coordinate along \(q_0=1\) in \(C=UB+a x^t B\). This leaves \(UP_0\) from the first term. At \(t+u\) the second term vanishes for every positive unit \(u\), since \(b_u=0\). Thus the common part already supplies one at those totals.

Let \(\sigma(b)\) be the \(q_0\) coordinate of \(ab\) in \eqn{coords}. The basis is useful because multiplying by \(a\) picks out the next coefficient of \(G\). With \(q_d=0\), the identity \((1+az)\sum_{j<d}q_jz^j=G(z)\) gives
\begin{equation}\label{eq:sigma}
       a q_j=e_{j+1}-q_{j+1},\qquad \sigma(q_j)=e_{j+1}\qquad(0\le j<d).
\end{equation}
Write \(S_i=\sigma(b_i)\) and \(S=\sum_i S_i x^i\). The coordinate calculation and the formula for \(P_j\) give
\begin{equation}\label{eq:rec}
       UP_0=C-x^t S,\qquad UP_j=x^tP_{j-1}\quad(1\le j<d).
\end{equation}
The part contributed by the reversed lighter terms is
\begin{equation}\label{eq:extra}
       K=J-UP_0=\sum_{j=1}^d e_j x^{t+j\delta}P_{j-1},
       \qquad J=C-x^t S+K .
\end{equation}
Indeed the \(j\)th summand on the right is \(e_j x^{js} U^{d-j}H\). In particular it starts at \(js\) if \(e_j\ne0\).

\begin{lemma}\label{lem:second}
We have \(e_2=1\), \(d\ge4\), \(b_{t-\delta}=0\) and \(K_{t+u}=0\) for every \(u\in\units\).
\end{lemma}
\begin{proof}
For each positive unit \(u\), we know \(c_{t+u}=1\) and \(b_u=0\). Thus \(K_{t+u}=J_{t+u}-1\le0\). Also \(K_t=0\), since \(K\) starts at \(s>t\). If the sum in \eqn{sum} vanishes, so does each term.

Since \(b_t=q_1=1-a\), equation~\eqn{sigma} gives
\[
       \sigma(1)=1,\qquad \sigma(a)=1-e_2,\qquad S_t=\sigma(1-a)=e_2 .
\]
Write \(p_i=\coef{i}P_0\), \(\ell_i=\coef{i}P_1\) and \(y=t-\delta<t\). Below \(t\) we have \(p_i=b_i\) by \eqn{coords}. At degree \(m+t=2t+s<3s\) only the first two terms of \(UK\) can contribute. Equations \eqn{rec} and \eqn{extra} give
\begin{align}
 0\ \ge\sum_{u\in\units}K_{t+u}
     &=\coef{2t}UP_0+e_2\coef{2t-\delta}UP_1 \notag\\
     &=1-e_2+e_2 b_y .\label{eq:sum1}
\end{align}
If \(b_y=1\), the right side is one. Thus \(b_y=0\), and \(e_2\ge1\). Now at \(2t\) only the first term of \(K\) can enter, and \(K_{2t}=p_y=0\). We get \(J_{2t}=1-e_2\), forcing \(e_2=1\). Equality in \eqn{sum1} makes every summand zero. Degree three would give \(e_3=a^3-a^2+a\), strictly between zero and one.
\end{proof}

\section{The third coefficient from opposite ends}\label{sec:third}

We next sum at \(2t+u\). This time the third term of \(K\) can enter, and its coefficient involves an integer of unknown sign. We will control that sign by going backwards in steps of \(\delta\). The resulting sum gives \(e_3\ge1\). To get \(e_3\le1\), we start at the other end of the dice.

\subsection{Two integer coordinates}

Recall that \(p_i,\ell_i\) are the coefficients of \(P_0,P_1\). Below \(2t\) only these two polynomials can enter \eqn{coords}. Since \(\sigma(1)=\sigma(1-a)=1\), we have
\begin{equation}\label{eq:two}
       b_i=p_i+(1-a)\ell_i,\qquad S_i=p_i+\ell_i=b_i+a\ell_i
       \qquad(i<2t).
\end{equation}
At the same time we can follow \(K\) using just these two coordinate polynomials. Put \(R_i=p_i+\ell_{i-\delta}\). As \(3s>t+m\), \eqn{extra} gives
\begin{equation}\label{eq:twoK}
      K_{t+i}=R_{i-\delta},\qquad
      J_{t+i}=c_{t+i}-S_i+R_{i-\delta}\qquad(i\le m).
\end{equation}
In particular, if \(i\le m\) and \(b_i>0\) then \(c_{t+i}=1\), so \(R_{i-\delta}\le S_i\).

To see which indices matter, reflect a positive unit \(u\) to \(m-u\). The zeros in Lemma~\ref{lem:second} now give
\[
                     0=K_{t+m-u}=R_{2t-u}.
\]
At the next translate we will need bounds on sums of the two coordinates at just these indices. We first show how a zero of \(R\) controls their signs.

\begin{lemma}\label{lem:descent}
If \(i<2t\) and \(R_i\le0\), then \(\ell_i\ge0\).
\end{lemma}
\begin{proof}
Suppose \(\ell_i<0\). Then \(b_i>0\) since a zero weight would have all coordinates zero. By \eqn{two}, \(p_i>0\) and the integer \(S_i=b_i+a\ell_i\) is strictly less than one. Thus \(S_i\le0\). We now have
\[
      \ell_{i-\delta}=R_i-p_i<0,\qquad
      R_{i-\delta}\le S_i\le0 .
\]
This reproduces both hypotheses of the contradiction at \(i-\delta\). Eventually the index is negative, where every coordinate vanishes.
\end{proof}

\subsection{The lower bound}

For every positive unit \(u\), apply Lemma~\ref{lem:descent} to \(R_{2t-u}=0\). It gives \(\ell_{2t-u}\ge0\), whence \(S_{2t-u}\ge0\). Also \(b_{2t-u}<1\), as the total \(2t\) already receives \(a b_t>0\). The integer \(p_{2t-u}=b_{2t-u}-(1-a)\ell_{2t-u}\) is therefore nonpositive. From \(R_{2t-u}=0\) we conclude \(\ell_{2t-u-\delta}\ge0\).

In each of the following sums it is the term at \(u=0\) that we want to bound. First,
\[
 \ell_{2t-\delta}\le\coef{2t-\delta}UP_1=p_{t-\delta}=0.
\]
By \eqn{two} this gives \(X:=p_{2t-\delta}\ge0\). Next,
\begin{equation}\label{eq:Sbound}
     S_{2t}\le\coef{2t}US=\sigma(1-a b_t)=e_3 .
\end{equation}
Indeed, \(\coef{2t}UB=1-a b_t=1-a+a^2=q_2\), and \(\sigma(q_2)=e_3\) by \eqn{sigma}.

We are ready to add at \(2t+u\). For \(u>0\) in \(\units\), Lemma~\ref{lem:chain} gives \(b_{t+u}\in\{0,a\}\). Both have \(\sigma\) coordinate zero. Since \(c_{2t+u}=1\), this gives \(K_{2t+u}\le0\). Also \(K_{2t}=0\). This time \(m+2t=3t+s<4s\), and \eqn{sum} yields
\begin{align}
    0\ \ge\sum_{u\in\units} K_{2t+u}
    &=\coef{3t}UP_0+\coef{3t-\delta}UP_1+e_3\coef{3t-2\delta}UP_2 \notag\\
    &=1-S_{2t}+X+e_3 W,\qquad W:=\ell_{2t-2\delta}.
       \label{eq:sum2}
\end{align}
Here \(c_{3t}=1\) by \eqn{ones}, since \(d\ge4\). Equation \eqn{twoK} at \(i=2t\) also gives \(X+W\le S_{2t}\), because \(b_{2t}>0\).

If \(e_3\le0\), we have \(W\le S_{2t}-X\le0\) by \eqn{Sbound}. Thus \(e_3W\ge0\), making the right side of \eqn{sum2} at least one. This proves \(e_3\ge1\).

\subsection{The upper bound}

Reflect both dice and use primes for their new coefficients and coordinate polynomials. The unit polynomial stays fixed. The distances \(t,s\) exchange places, so the shift \(\delta=s-t\) changes sign in the coordinate formulas. In particular \(N\) becomes \(N^*\), \(H\) becomes \(H^*\), and the new comparison polynomial is \(N H^*=J^*\). The two-coordinate formula \eqn{two} holds for \(i<2s\). The first two terms in the reflected version of \eqn{extra} now start at \(t,2t\), so
\begin{equation}\label{eq:back}
           (J^*)_{t+i}=c'_{t+i}-S'_{i-\delta}+p'_i+\ell'_{i+\delta}
                  \qquad (i<2t).
\end{equation}

We claim that \(\ell'_j\le1\) for \(j<2t+\delta\). Induct upwards from the zero coefficients at negative indices. For \(j\ge0\) put \(i=j-\delta\). Knowing \(\ell'\le1\) at the smaller indices \(i\) and \(i-\delta\) gives
\[
 p'_i=b'_i-(1-a)\ell'_i>-1,\qquad
 S'_{i-\delta}=b'_{i-\delta}+a\ell'_{i-\delta}<2.
\]
By integrality \(p'_i\ge0\) and \(S'_{i-\delta}\le1\). If the latter coordinate is positive then \(b'_{i-\delta}>0\), so \(c'_{t+i}=1\) because \(t+i=s+i-\delta\). Thus \eqn{back} gives \(\ell'_j\le(J^*)_{t+i}\le1\).

At \(i=2t\) the same estimates give \(c'_{3t}-S'_{2t-\delta}+p'_{2t}\ge0\). Now \(\ell'_{2t+\delta}=\ell'_m=0\), since \(b'_m=0\) by fullness at \(m\). Exactly one new term enters \eqn{back}, namely \(e_3\coef{2s}P'_2=e_3\). Hence \(1\ge(J^*)_{3t}\ge e_3\).

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:structure}]
We have \(e_1=e_2=e_3=1\). Degree four would give \(e_4=a-a^2+a^3-a^4\) strictly between zero and one. Thus \(d\ge5\). Lemmas~\ref{lem:symmetry} and~\ref{lem:chain} give the assertions about the units.
\end{proof}

We retain one more consequence of the two sums. With \(e_3=1\), \eqn{Sbound} and \eqn{sum2} give
\begin{equation}\label{eq:W}
                W=\ell_{2t-2\delta}\le S_{2t}-1-X\le0 .
\end{equation}
This sign will exclude the equality case for an arithmetic progression.

\section{Two totals separated by the first gap}\label{sec:progression}

We know the first four terms of \(G\) are \(1+z+z^2+z^3\). How long can the ones continue? If all \(e_j=1\) for \(0\le j<d\), the equation for \(a\) gives
\[
             |e_d|=a-a^2+\cdots+(-1)^{d-1}a^d
                    =a\,\frac{1-(-a)^d}{1+a}<1 .
\]
This contradicts \(e_d\in\Z\setminus\{0\}\). Let \(k<d\) be the first index with \(e_k\ne1\). Then \(k\ge4\). Taking reciprocals of the series for \(G\), we get
\begin{equation}\label{eq:f}
      F(z)=1-z+\sum_{j\ge k}f_j z^j,\qquad f_k=1-e_k\in\Z\setminus\{0\}.
\end{equation}
The advantage of the reciprocal is that the intervening ones become zeros.

As in Baravelli's comparison of the first differing coefficients \cite[\S3]{baravelli}, we use \(C F(x^t/U)=J F(x^s/U)\), which follows from \eqn{ratio}. Multiply by \(U\) and move the constant and linear terms to the left. This gives
\begin{equation}\label{eq:E}
 E:=(U-x^s)J-(U-x^t)C
    =\sum_{j\ge k} f_j U^{1-j}(x^{jt}C-x^{js}J).
\end{equation}
We will compare the first coefficient on the right with the one \(r\) places later. So far the spacing of the units is arbitrary.

\begin{lemma}\label{lem:E}
The coefficients of \(E\) vanish below \(kt\), and
\begin{equation}\label{eq:read}
         E_{kt}=f_k,\qquad E_{kt+r}=(2-k-J_{r-k\delta}) f_k .
\end{equation}
\end{lemma}
\begin{proof}
Only \(x^{kt}C\) in the first summand can supply the coefficient at \(kt\). At \(kt+r\) it contributes \(f_k\) times
\(\coef{r}C/U^{k-1}=c_r-(k-1)c_0=2-k\). The corresponding reversed term uses index \(r-k\delta<r\), so its contribution is \(-f_k J_{r-k\delta}\). As in Lemma~\ref{lem:trace}, the later forward terms vanish by \eqn{zeros}, and the later reversed terms start too late.
\end{proof}

\subsection{Cancellation for equally spaced units}

Suppose now that \(U=1+x^r+\cdots+x^{pr}\). Multiplication by \(U\) adds a row of \(p+1\) coefficients at spacing \(r\). Moving that row forward by \(r\) keeps all but one entry. This is the reason to subtract the two coefficients in \eqn{read}.

\begin{proof}[Proof of Theorem~\ref{thm:progression}]
Write \(Z=J-C\). Since \((1-x^r)U=1-x^{m+r}\), we have
\[
         \coef{kt+r}(1-x^r)UZ=Z_{kt+r}-Z_{kt-m}.
\]
In \(E=UZ-x^sJ+x^tC\), the two coefficients from \(x^tC\) cancel by \eqn{ones}. Also \(c_{kt+r}=1\) since \(k<d\). Thus \eqn{read} gives
\begin{equation}\label{eq:cancel}
  (1-k-J_{r-k\delta}) f_k
     =J_{kt+r}-1-Z_{kt-m}-J_{kt+r-s}+J_{kt-s}.
\end{equation}
The left side has absolute value at least \(k-1\ge3\). On the right, \(J_{kt+r}-1\) lies in \([-1,0]\), and each of the two differences \(-Z_{kt-m}\) and \(J_{kt-s}-J_{kt+r-s}\) lies in \([-1,1]\). Only \(-3\) is possible. It requires \(k=4\), \(f_4=1\) and \(Z_{4t-m}=1\).

To see why this last change from zero to one is impossible, put
\[
                 w=4t-m=2t-\delta,\qquad z=w-s=t-2\delta .
\]
We have \(J_w=1\), \(c_w=0\). Since \(w<2t\), the constant and linear terms of \eqn{ratio} give
\[
                 1=J_w=c_w-b_{w-t}+b_z .
\]
Here \(C/U\) agrees with \(B\) below \(t\). Hence \(b_z=1\), so \(z\ge0\), and fullness at \(z\) gives \(b_{z-r}=0\).

By \eqn{rec}, \(P_1=x^t P_0/U\). Below \(t\), \(P_0\) agrees with \(B\). It follows that the coefficient bounded in \eqn{W} is
\[
    W=\ell_{2t-2\delta}=\coef{z}B/U
      =\coef{z}\frac{(1-x^r)B}{1-x^{m+r}}=b_z-b_{z-r}=1,
\]
contrary to \(W\le0\).
\end{proof}

\section{A lighter label in an end gap}\label{sec:end}

The units may now be irregularly spaced. By symmetry, three units form an arithmetic progression, so Theorem~\ref{thm:progression} leaves at least four units. By Lemma~\ref{lem:chain} we have \(u_j\ge jr\) and \(m\ge3r\). Recall that \(t<s\). It suffices to exclude \(t<r\), since the two end gaps have length \(r\).

The cancellation in \eqn{cancel} is no longer available. Instead we will use \eqn{read} at \(kt+r\) alone. Its absolute value is at least \(k-2\), so many of the coefficients in \(U(J-C)\) must change in the same direction. We first show why a decrease from one to zero can be expensive. For a range of indices it requires a weight greater than \(1/2\) on the second die. All such weights in our comparison contribute to the \emph{same} total.

\subsection{When a contribution exceeds half}

We give the first estimate in a slightly larger range for use in Section~\ref{sec:values}.

\begin{lemma}\label{lem:half}
If \(t<2r\), then \(b_{2t}=1-a+a^2\) and \(a<1/2\).
\end{lemma}
\begin{proof}
At total \(2t\), the lighter label contributes \(a(1-a)>0\). Every unit \(u\ge2r\) samples an index \(2t-u<t\), where the weight is binary. The remaining positive unit \(r\) also samples a binary weight. For \(t<r\) this is immediate. If \(r<t<2r\), then \(b_{t-r}=0\) by the equation at \(t\). At \(2t-r\) the lighter label therefore contributes zero, and every positive unit samples an index at most \(2t-2r<t\). This proves that \(b_{2t-r}\) is integral in this case too.

The binary contributions from positive units at \(2t\) must all vanish. Thus \(b_{2t}=1-a+a^2\). At \(2t+r\), the unit \(r\) and the lighter label \(t\) together supply
\[
                 b_{2t}+a b_{t+r}=1-a+2a^2\le1
\]
by \eqn{chain}. Hence \(a\le1/2\), and equality is impossible for an algebraic integer.
\end{proof}

Assume \(t<r\) for the rest of the section. Write
\[
         h=k-1\ge3,\qquad Z=J-C,\qquad T=C/U,\qquad D=J/U .
\]
Both quotients are integer power series. A one in \(T\) can be thought of as adding a copy of the unit pattern to \(C\). This interpretation relies on nonnegativity, which we need only near the start.

\begin{lemma}\label{lem:early}
For \(i<2r+t\) the coefficient \(T_i\) is binary and
\[
                T_i=1\quad\Longrightarrow\quad b_i=1-a b_{i-t}>1/2.
\]
Also \(D_i\ge0\) for \(i<\min(kt,2r+t)\).
\end{lemma}
\begin{proof}
Below \(t\), \(T\) and \(B\) agree. For \(i<r+t\) every positive unit samples this range. Subtracting these contributions in \(C=UT\) and in \eqn{full} gives
\[
             T_i=c_i-\sum_{u\in\units,\ u>0}T_{i-u}
                  =b_i+a b_{i-t}.
\]
Thus \(T_i\) is binary, a zero forces \(b_i=0\), and a one forces \(b_i>1/2\) by Lemma~\ref{lem:half}.

For \(i<2r+t\) all positive units now sample the range below \(r+t\). At most one of the sampled \(T_{i-u}\) can be one, because two corresponding weights greater than \(1/2\) would overfill total \(i\). If there is one, \(c_i=1\) and \(T_i=0\). Otherwise all sampled weights vanish, so again \(T_i=c_i=b_i+a b_{i-t}\). This proves the assertions about \(T\).

For \(D\), divide \eqn{ratio} by \(U\). The first mixed term starts at \(m\ge3r\), and \(s>2r\). Thus for \(i<\min(kt,2r+t)\), \eqn{f} gives
\begin{equation}\label{eq:D}
       D_i=T_i-\coef{i-t}T/U+\coef{i-s}T/U
          =T_i-T_{i-t}+T_{i-t-r}+T_{i-s}.
\end{equation}
Indeed \(i-t<2r\), \(i-s<r\), and \(1/U\) agrees with \(1-x^r\) below \(2r\) by the smallest-gap property.

The only possible negative term is \(-T_{i-t}\). If \(T_{i-t}=1\), then \(b_{i-t}>0\), giving \(c_i=1\). Moreover \(b_{i-t}=1-a b_{i-2t}\), so fullness at \(i-t\) gives \(b_{i-t-u}=0\) for each positive unit \(u\). Now \(T_{i-u}=1\) would imply \(b_{i-u}=1-a b_{i-u-t}=1\), impossible alongside \(a b_{i-t}>0\) at \(i\). Thus \(T_i=c_i=1\), as needed in \eqn{D}.
\end{proof}

\subsection{Which coefficients can change?}

Before its first nonzero term at \(kt\), equation \eqn{E} divided by \(U\) gives
\begin{equation}\label{eq:Z}
                Z_{t+i}=D_{i-\delta}-T_i\qquad (i<ht).
\end{equation}
In this same range \(T_i=S_i\). Indeed \(UP_0=CF(x^t/U)\) by the definition of \(N\). Modulo \(x^{kt}\) this is \(C-x^t T\) by \eqn{f}, and it equals \(C-x^t S\) by \eqn{rec}.

If \(Z_{t+i}>0\), then \(c_{t+i}=0\). This forces \(b_i=0\), hence \(T_i=S_i=0\), and \eqn{Z} gives \(D_{i-\delta}=1\). For changes in the other direction, whenever \(D_{i-\delta}\ge0\) we get
\begin{equation}\label{eq:negative}
      T_i\ge0,\qquad
      Z_{t+i}<0\ \Longrightarrow\ T_i\ge1\qquad (i<ht).
\end{equation}
For the first inequality use the preceding argument if \(Z_{t+i}>0\), and \eqn{Z} otherwise. In particular, for \(i<\min(ht,2r+t)\) a negative change forces \(b_i>1/2\).

\subsection{Counting changes at one total}

\begin{proof}[Proof of Theorem~\ref{thm:end}]
Set
\[
       n=kt+r,\qquad x_0=n-s=(h+2)t+r-m,\qquad i_j=ht+r-u_j .
\]
The unit \(u_j\) samples the change at \(n-u_j=t+i_j\). A decrease can force a large weight at \(i_j\), and an increase can force a one in \(D\) at \(i_j-\delta=x_0-u_j\). Adding back \(u_j\) shows why the two signs lead us to different totals
\[
                  i_j+u_j=ht+r,\qquad (i_j-\delta)+u_j=x_0 .
\]
At \(n\), equations \eqn{E} and \eqn{read} give
\begin{equation}\label{eq:count}
      -(h-1+J_{r-k\delta}) f_k
             =1-J_{x_0}+\sum_{j=0}^{p} Z_{t+i_j}.
\end{equation}
The one is \(c_{ht+r}\) from \eqn{ones}. Only \(j\le h\) can contribute, since \(u_{h+1}\), if present, is at least \((h+1)r>ht+r\) and \(Z\) vanishes below \(t\). The terms \(j=0,1\) are nonpositive since \(c_n=c_{kt}=1\). For \(j\ge2\) we have \(i_j<ht\), so \eqn{Z} applies.

\smallskip
\noindent\textit{If \(f_k<0\), we need at least \(h-2\) positive changes.}
Indeed the left side of \eqn{count} is at least \(h-1\), and \(1-J_{x_0}\) can supply at most one. Each positive change requires \(j\ge2\) and \(D_{x_0-u_j}=1\), so \(u_j\le x_0\). Some such \(j\) must be at least \(h-1\). Consequently
\[
              (h-1)r\le m,\qquad
              (h-1)r\le x_0=(h+2)t+r-m<4r.
\]
This leaves only \(h=3,4\).

For \(h=3\), \(m\ge3r\) gives \(x_0<2r+t<3r\). Only \(j=2\) can contribute positively. But \(x_0<kt\) as well, since \(r<s\). Lemma~\ref{lem:early} makes \(D\) nonnegative through \(x_0\), so \(D_{x_0-u_2}=1\) forces \(J_{x_0}=\coef{x_0}UD=1\). We lose the initial one in \eqn{count} and the right side is at most one.

For \(h=4\) we need two positive changes. Since \(x_0<4r\), they must be at \(j=2,3\), giving \(x_0\ge3r\). Thus \(m\le6t-2r<4r\), leaving exactly the four units \(0,r,m-r,m\). The required ones in \(D\) occur at \(x_0-m\) and \(x_0-m+r\). The latter index is less than \(2r\) and at most \(x_0<kt\). All earlier coefficients of \(D\) are nonnegative, so the units \(r,0\) together give \(J_{x_0-m+r}\ge2\).

\smallskip
\noindent\textit{If \(f_k>0\), we need at least \(h-1\) negative changes.}
Here \(1-J_{x_0}\ge0\) can only increase the number needed. Among the indices
\[
                            j\ge\max(2,h-2)
\]
at most one can contribute negatively. For these indices \(i_j<ht\) and \(i_j\le ht+r-(h-2)r<2r+t\), using \((h-1)t<(h-1)r\). Thus \eqn{negative} and Lemma~\ref{lem:early} force \(b_{i_j}>1/2\) for each negative change. Every such weight occurs at total \(i_j+u_j=ht+r\).

Suppose first that \(m\ge(h-1)r\). We will also rule out a negative change at \(j=1\). Put \(y_0=ht-\delta=(h+2)t-m\). Then \(y_0<2r+t\) and \(y_0<kt\). Thus \(D\) is nonnegative through \(y_0\), and \eqn{negative} makes \(T\) nonnegative below \(ht\). Since \(C=UT\), this gives \(T_{ht}\le c_{ht}=1\). Reading \(E/U\) at its first nonzero coefficient yields
\[
               J_{kt}=1-T_{ht}+D_{y_0}+f_k\ge1 .
\]
It follows that \(J_{kt}=T_{ht}=1\). The term \(j=1\) in \eqn{count} is zero. For \(h\ge4\) this leaves at most \(h-3\) negative terms among \(0,\ldots,h-3\) and at most one more thereafter. For \(h=3\) we have \(ht<2r+t\), so \(b_{ht}>1/2\) already occurs with unit \(r\) at \(ht+r\). It precludes every negative change with \(j\ge2\). In either case we fall short of \(h-1\).

Finally suppose \(m<(h-1)r\). Since \(m\ge3r\), we have \(h\ge5\). There are at most \(h-1\) units, so we need exactly that many, all giving negative changes. In particular \(m\ge(h-2)r\). The last two units \(m-r,m\) sample the indices \(v,v-r\), where \(v=ht+2r-m<ht\). We have
\[
            v-\delta=(h+2)t+2r-2m<2r+t,
\]
since \(2m\ge2(h-2)r\ge(h+1)r\). Also \(v-\delta<ht<kt\). Lemma~\ref{lem:early} and \eqn{negative} make \(T\) nonnegative through \(v\), with \(T_v,T_{v-r}\ge1\). Now \(c_v=\coef{v}UT\ge2\) from the units \(0,r\) alone. This final contradiction excludes the first gap, and reflection excludes the last.
\end{proof}

\section{Eleven distinct probabilities below the maximum}\label{sec:values}

We prove Corollary~\ref{cor:partner} in two stages. Here we count distinct weights. Sections~\ref{sec:mass} and~\ref{sec:positions} count the labels carrying them. Our earlier coefficient argument \cite[\S3]{values} produces two weights in each degree \(1,\ldots,d-1\), and a third in some degrees if there is room. Long \cite[\S4]{long-two} used \(d\ge3\) to obtain \(2d-2\ge4\) in the single-label case. Theorem~\ref{thm:structure} raises this to eight. We will get ten values by reading one more position in suitable degrees. For the eleventh we sometimes have to distinguish two cubics with the same leading coefficient.

\subsection{Reading from one end}
Theorem~\ref{thm:end} gives \(r<t<s\). Neither \(t\) nor \(s\) is a difference of units, since \(b_t=b'_s=1-a>0\) and \eqn{zero} applies at both ends. In particular neither equals \(2r\), since the other would be \((m-r)-r\). If \(2r\) is a unit, the same reasoning excludes \(s=3r\), since then \(t=(m-r)-2r\).

We can read from either end. For now call the distance to the lighter label \(t\) in the chosen orientation. Expand
\begin{equation}\label{eq:divide}
      B=\frac{C}{U+a x^t}=\sum_{j\ge0}(-a)^j x^{jt}\frac{C}{U^{j+1}},
      \qquad Q_j(v):=\coef{v}C/U^{j+1}.
\end{equation}
For \(0\le v<t\), the weight \(b_{jt+v}\) is a polynomial in \(a\) of degree at most \(j\), with coefficient of \((-a)^j\) equal to \(Q_j(v)\). At \(v=0,r\) these coefficients are
\[
                             1,\qquad 1-(j+1)=-j .
\]
For \(1\le j<d\) they are nonzero and different. The resulting \(2d-2\) polynomials have distinct degrees or distinct leading coefficients. Neither a coincidence between their values nor a rational value is possible, since either would give a nonzero polynomial over \(\Q\) of degree below \(d\) vanishing at \(a\). All these weights therefore lie strictly between zero and one.

\smallskip
\noindent\textit{If one endpoint distance exceeds \(2r\),} use that end. At \(v=2r\) the same calculation gives
\begin{equation}\label{eq:q2r}
             Q_j(2r)= c_{2r}+(j+1)(j/2-U_{2r}).
\end{equation}
Indeed the first two positive units are \(r\) and a position at least \(2r\), by Lemma~\ref{lem:chain}. Thus \(U\equiv 1+x^r+U_{2r}x^{2r}\pmod{x^{2r+1}}\). For \(j\ge3\) this gives \(Q_j(2r)\ge2\). The new leading coefficient differs from \(1,-j\), giving one further value for \(3\le j<d\). The count is now \(3d-5\ge10\). This case always applies with at least five units, since their span is at least \(4r\) and the two endpoint distances differ.

\subsection{Four units and degree five}\label{sec:quintic}

Return to \(t<s\). If \(s<2r\), we have \(m<4r\) and hence exactly four units. We will rule out degree five for this spacing. The following calculation also applies to four units more widely spaced, as we will need in Section~\ref{sec:mass}.

\begin{lemma}\label{lem:quintic}
If there are four units and \(d=5\), the minimal polynomial of \(a\) is
\[
                  p(X)=X^5-X^4+X^3-X^2+2X-1,
                  \qquad \tfrac12<a<\tfrac35 .
\]
\end{lemma}
\begin{proof}
The first index \(k<d\) with \(e_k\ne1\) must be four. By \eqn{read},
\[
               -4\ \le\ E_{4t+r}=(2+J_{r-4\delta})(e_4-1)\ \le\ 3 .
\]
For the inequalities use \(E=U(J-C)-x^s J+x^t C\). The two terms at units \(0,r\) are nonpositive by \eqn{ones}, the other two are in \([-1,1]\), and \(c_{3t+r}-J_{4t+r-s}\) is zero or one. Thus \(-1\le e_4\le2\). Now
\[
      e_5=e_4a-a^2(1-a)(1+a^2),\qquad (e_4-1)a<e_5<e_4a .
\]
The integer \(e_5\) is nonzero, which excludes \(e_4=0,1\). If \(e_4=-1\) then \(e_5=-1\), giving \((1-a)(1-a^2-a^4)=0\), impossible in degree five. This leaves \(e_4=2,\ e_5=1\), as claimed. Finally
\[
           p'(X)=2(1-X)+X^2(5X^2-4X+3)>0\qquad(0<X<1).
\]
Since \(p(1/2)<0<p(3/5)\), the root lies in the stated interval.
\end{proof}

Thus \(s<2r\) forces \(d\ge6\), since \(t<2r\) gives \(a<1/2\) by Lemma~\ref{lem:half}. We now have at least ten values in all cases.

\subsection{Finding an eleventh value}

We already have \(2d-2\) values, or \(3d-5\) when \(s>2r\). Only two cases give exactly ten. Read from the right, writing \(Q'_j(v)=\coef{v}C^*/U^{j+1}\). For \(d=5\) we have \(s>2r\) and used offsets \(0,r\) in degrees one through four and \(2r\) in degrees three and four. For \(d=6\) with \(s<2r\) we used just \(0,r\) in degrees one through five. Here \(2r\) is absent from the four units \(0,r,m-r,m\), since \(m=3r\) would give an arithmetic progression.

\smallskip
\noindent\textit{Suppose one of \(2r,3r\) is missing from the units.} We want a quadratic coefficient different from \(1\) and \(-2\). If \(2r\) is a unit, \eqn{q2r} gives \(Q'_2(2r)=1\) again, so we try \(3r\). Let \(v\) be the first missing multiple among \(2r,3r\). Then \(v<2s\), \(v\ne s\) and \(v-s<r\). At distance \(2s+v\) the coefficient of \((-a)^2\) is
\[
          Q'_2(v)=
          \begin{cases}
             c'_{2r}+3 & v=2r,\\
             c'_{3r}+2 & v=3r.
          \end{cases}
\]
The first line follows from \eqn{q2r}. For the second, \(U=1+x^r+x^{2r}\) through degree \(3r\) by the minimum gap. Hence \(U^{-3}\) agrees there with \((1-x^r)^3(1+3x^{3r})\), and \(c'_0=c'_r=c'_{2r}=1\).

The only possible higher term is cubic, with coefficient \(Q'_3(v-s)=c'_{v-s}\). If this is zero, the new quadratic has leading coefficient at least two, whereas the old ones have \(1,-2\). If it is one, the only old cubic with that leading coefficient in \(-a\) is \(b'_{3s}\). Its quadratic coefficient is just \(Q'_2(s)=1\). Indeed \(s<v\), so only multiples of \(r\) occur in \(U\) through degree \(s\). At the full total \(s\), each \(b'_{s-kr}\) for \(0<kr<s\) vanishes. Thus each \(c'_{s-kr}\) also vanishes by \eqn{full}, leaving only \(c'_s=1\) in \(Q'_2(s)\).

\smallskip
\noindent\textit{Suppose both \(2r,3r\) are units.} Now \(d=5\) and \(s>2r\). At distance \(3s+3r\) the possible quartic coefficient \(c'_{3r-s}\) vanishes by \eqn{zero}, since \(3r-s<r\) and \(3r\) is a unit. Through degree \(3r\) we have \(U^{-4}=(1-x^r)^4\), so
\[
                     Q'_3(3r)=1-4+6-4=-1 .
\]
The old cubics have leading coefficients \(1,-3,3\). In either case the new polynomial is nonconstant, different from all ten earlier ones and of degree below \(d\). It gives the required eleventh submaximal probability.

\section{Counting lighter labels by total weight}\label{sec:mass}

Let \(q=|\units|\ge4\), and let \(\lambda\) count the labels on the second die of weight strictly between zero and one. We need \(\lambda\ge301\). Recall that \(r<t<s\), \(s+t=m\), and \(d\) is the degree of \(a\).

The larger \(d\) is, the more positions we can read from \eqn{divide}. In Section~\ref{sec:positions} we will find at least \(6d-11\) different positions, enough as soon as \(d\ge52\). Here we handle \(5\le d\le51\). Even in degree five, when only a few positions are visible in \eqn{divide}, the total weight can force hundreds of light labels.

\subsection{How reflection counts the lighter labels}

The sum \(B(1)\) includes the units on the second die. We can still use the \emph{entire} sum as a lower bound on the number of lighter labels. Every positive weight \(b_i\) needs help to complete the total \(i+t\). We will count it once for each unit that helps.

\begin{lemma}\label{lem:mass}
For \(b_i>0\) put \(k_i=\#\{u\in\units:b_{i+t-u}>0\}\). Then \(k_i\ge1\) and
\begin{equation}\label{eq:mass}
       \lambda\ge\sum_{i:b_i>0}k_i b_i\ge B(1)\ge\frac{|N(1)|}{q+a},
       \qquad N(1)=\sum_{i=0}^d e_i q^{d-i}.
\end{equation}
\end{lemma}
\begin{proof}
At total \(i+t\), the lighter label contributes \(a b_i\), leaving \(1-a b_i\) strictly between zero and one. Thus at least one unit \(u\) helps, and each such unit uses a label \(j=i+t-u\) with \(0<b_j<1\).

Group the pairs \((i,u)\) by \(j\). For fixed \(j\) all the \(i\)'s are distinct, since \(i,j\) determine \(u\). By symmetry the unit \(m-u\) sends each \(b_i\) in the group to the same total,
\[
                         i+(m-u)=j+s.
\]
Their sum is at most one. There are at most \(\lambda\) groups. Finally \(AB=NH\) gives \(B(1)=N(1)H(1)/(q+a)\) with \(H(1)\) a nonzero integer. The formula for \(N(1)\) follows from \(N=U^dG(x^t/U)\).
\end{proof}

\noindent\textit{The case \(q=4,d=5\).} By Lemma~\ref{lem:quintic}, \(N(1)=-p(-4)=1369\) and \(a<3/5\). Thus \(\lambda\ge B(1)\ge1369/(4+a)>297.60\). Counting the weights \(1-a\) and \(a\) twice adds just one per end. To get past 300 we look for a third label at each end with \(k_i\ge2\).

Put \(n=\deg B\). Reading from the right gives the same counts, since reflection sends \(u+j=i+t\) to \((m-u)+(n-j)=(n-i)+s\).

From either end write \(y=t\) or \(s\) and denote the weights by \(\beta\). Since \(a>1/2\), Lemma~\ref{lem:half} and the exclusion of \(t=2r\) give \(s>t>2r\). We have
\[
           \beta_y=1-a,\qquad \beta_{y+r}=a,\qquad \beta_{y+2r}=1-a .
\]
The first two follow from Section~\ref{sec:units} and \eqn{chain}. At \(y+2r\), unit \(r\) supplies \(a\). The lighter label cannot supply a further \(a\), since \(2a>1\) and \(\beta_{2r}\) is binary. Units \(m-r,m\) sample binary weights below \(y\), so these contributions also vanish. Unit zero supplies \(1-a\).

At totals \(2y+r,2y+2r\) the units \(0,r\) both contribute, since the weights at \(2y,2y+r,2y+2r\) are positive by \eqn{divide} and \eqn{q2r} with \(j=2\). At \(2y+r\) the lighter label also supplies \(a^2\). Hence
\[
                  0<\beta_{2y}\le1-a^2<1-a+a^2.
\]
The last expression is the weight the units must supply at \(2y\), so at least two contribute there too.

The six labels are distinct, since \(n\ge4m\) by \(AB=NH\) and the largest distances sum to \(m+4r<2m\). Thus each end adds at least \(2-a\) to \(B(1)\) in \eqn{mass}. Using \(a<3/5\), we get
\[
        \lambda\ge\frac{1369}{4+a}+2(2-a)>
              \frac{1369}{4+3/5}+\frac{14}{5}>300 .
\]
For the remaining cases we bound the cancellation in \(N(1)\) without determining the minimal polynomial.

\subsection{Keeping only the units below the lighter label}

The first four terms of \(N(1)\) are \(q^d,q^{d-1},q^{d-2},q^{d-3}\). We need to keep the later terms from cancelling too much of this sum. To bound \(e_j\), multiply \eqn{ratio} by \(G(x^t/U)\) to get
\begin{equation}\label{eq:compareG}
                  J G(x^t/U)=C G(x^s/U).
\end{equation}
Read degree \(jt\). The term with \(e_j\) contributes \(e_j\) on the left and nothing on the right. We can first multiply both sides by any series with constant term one and this remains true.

How can we limit the contributions from the earlier \(e_i\)? Multiplying by \(U^{j-2}\) leaves \(U^{j-2-i}\) for \(i\le j-2\). Each copy of \(U\) costs a factor of \(q\) in a bound on a coefficient, since it adds \(q\) translates. When at least three copies remain, we can save a factor of eight by keeping only the units below \(t\) in three of them. Indeed, write
\[
 V=\sum_{\substack{u\in\units\\u<t}}x^u,\qquad
 Y=U-V,\qquad v=V(1),\quad h=Y(1).
\]
Every unit below \(t\) reflects to one above \(t\), so \(v\le q/2\). The price of the replacement is that we must deal with negative powers of \(U\) in the last few terms. They occur at indices so small that we can bound them using the original dice.

For \(P=C,J\) and \(k\in\Z\), put
\[
                  D_k(P)=U^k(V/U)^3P.
\]
Our multiplier is \(U^{j-2}(V/U)^3\). For \(5\le j\le d\), equation~\eqn{compareG} gives
\begin{equation}\label{eq:filtered}
 e_j=\sum_{i=0}^{j-1}e_i
 \left(\coef{jt-is}D_{j-2-i}(C)-\coef{(j-i)t}D_{j-2-i}(J)\right).
\end{equation}
With \(k=j-2-i\), both indices are at most \((k+2)t\). The second is exactly \((k+2)t\).

\begin{lemma}\label{lem:cost}
The absolute value of the difference in parentheses in \eqn{filtered} is at most
\[
\begin{array}{c|ccccc}
      k& -1&0&1&2&\ge3\\ \hline
      \text{bound}&1&2&q+2h&q^2-vh&q^k/8 .
\end{array}
\]
If the difference for \(k=0\) has absolute value two, the one for \(k=-1\) vanishes.
\end{lemma}

\begin{proof}
For \(k\ge3\), \(D_k(P)=U^{k-3}V^3 P\). Both coefficients lie between zero and \(q^{k-3}v^3\le q^k/8\). We next explain how to deal with the divisions in the four remaining columns.

Below \(t\) both \(C/U\) and \(J/U\) agree with \(B\), whose coefficients there are binary. Consequently, for \(w<2t\),
\begin{equation}\label{eq:tailunit}
    \coef{w} YP/U=\coef{w}YB\ \in\ \{0,1\},\qquad
    0\le\coef{w}YB\le P_w\qquad(P=C,J).
\end{equation}
For \(C\) this follows from \(C=UB+a x^t B\), since each term of \(Y\) starts after \(t\). For \(J\), equation~\eqn{ratio} gives
\[
                     J_w=c_w-b_{w-t}+b_{w-s}\qquad(w<2t).
\]
The only possible loss is when \(b_{w-t}=1\). Then the total \(w\) already receives \(a>0\), so the integer \(\coef{w}YB\) must vanish. This proves \eqn{tailunit}.

\smallskip
\noindent\textit{For \(k=-1\),} the factor \((V/U)^3=(1-Y/U)^3\) has no effect through degree \(t\). The first index in \eqn{filtered} is less than \(t\), so its coefficient is binary. The second coefficient is \(\coef{t}J/U=0\), since \(\coef{t}C/U=b_t+a=1\) and \eqn{ratio} subtracts one there.

\smallskip
\noindent\textit{For \(k=0\),} through degree \(2t\) we have
\[
                     D_0(P)=P-3YP/U .
\]
Below \(2t\) the coefficients are in \(\{-2,0,1\}\) by \eqn{tailunit}. The second coefficient in \eqn{filtered} is zero. Indeed \(J_{2t}=0\) by the proof of Lemma~\ref{lem:second}, and \(\coef{2t}YJ/U=\coef{2t}YB=0\) since \(a b_t>0\). This proves the bound of two.

The two columns just considered use related indices. Put \(w=2t-(j-2)\delta<2t\). The first indices for \(k=-1,0\) are \(w-s,w\), so the differences are respectively
\[
               b_{w-s},\qquad c_w-3\coef{w}YB .
\]
If the latter is \(-2\), then \(c_w=\coef{w}YB=1\). Total \(w\) is full from \(Y\) alone, forcing \(b_{w-t}=0\). Thus \(J_w=1+b_{w-s}\) is binary, and \(b_{w-s}=0\).

\smallskip
\noindent\textit{For \(k=1\),} through degree \(3t\) we have
\[
                  D_1(P)=VP+Y(-2P+3YP/U).
\]
The outside \(Y\) samples the parentheses only below \(2t\). There each coefficient lies in \([-2,1]\) by \eqn{tailunit}. Hence both coefficients of interest lie in \([-2h,v+h]\), an interval of length \(q+2h\).

\smallskip
\noindent\textit{For \(k=2\),} use the exact identity
\[
                  D_2(P)=V^2P-VYP+Y^2(P-YP/U).
\]
Through degree \(4t\), the last parentheses are sampled only below \(2t\), where their coefficients are binary. Thus the interval is \([-vh,v^2+h^2]\), of length \(q^2-vh\).
\end{proof}

\subsection{How far the estimate reaches}\label{sec:recurrence}

We compare each term of \(N(1)\) with the sum of the first four. Put
\[
 M=1+q^{-1}+q^{-2}+q^{-3},\qquad z_i=\frac{|e_i|}{q^i M}.
\]
Thus \(z_0+z_1+z_2+z_3=1\). At \(4t\), \eqn{E} gives \(E_{4t}=1-e_4\), including zero if the first departure comes later. This coefficient is a sum of \(q\) differences of binary digits plus \(1-J_{4t-s}\), since \(c_{3t}=1\). Hence
\[
              |e_4|\le q+1,\qquad z_4\le\frac{1}{q(q^2+1)}\le\frac1{68}.
\]

Divide the bounds in Lemma~\ref{lem:cost} by \(q^{j-i}=q^{k+2}\). For \(k=1,2\) the respective bounds become
\[
          \frac{q+2h}{q^3}\le\frac18,\qquad
          \frac{q^2-vh}{q^4}\le\frac3{64}.
\]
Both are equalities for \(q=4\), since \(v=h=2\). For \(q\ge5\) use \(3/q^2\) and \(1/q^2\), respectively. The first two columns cannot both attain their largest absolute values. According as the second has absolute value at most one or equal to two, we get the two alternatives in
\begin{equation}\label{eq:majorant}
 z_j\le \max\left\{\frac{z_{j-1}}4+\frac{z_{j-2}}{16},\frac{z_{j-2}}8\right\}
          +\frac{z_{j-3}}8+\frac{3z_{j-4}}{64}+\frac1{128}\sum_{i=0}^{j-5}z_i
                   \qquad(5\le j\le d).
\end{equation}

One linear recurrence suffices for all \(q\). Start at
\[
 (R_0,R_1,R_2,R_3)=\frac1{85}(64,16,4,1),\qquad R_4=\frac1{68},
\]
and take equality in \eqn{majorant} with the \emph{first} alternative. This works because \(R_4\ge R_3/4\) and each subsequent \(R_j\) includes \(R_{j-1}/4\). Thus \(R_{j-1}\ge R_{j-2}/4\), exactly what makes the first alternative at least as large as the second.

We claim \(z_j\le R_j\) for \(4\le j\le d\). For the initial four entries, \(z_1=1/(q+1+q^{-1}+q^{-2})\) decreases for \(q\ge4\), as do \(z_2,z_3\). Their lost mass goes to \(z_0\), which has the smallest multiplier among those four in \emph{both} alternatives of \eqn{majorant}. Indeed the second omits only \(z_{j-1}\), whose index is at least four. Replacing the first four entries by \(R_0,\ldots,R_3\) can therefore only increase each bound. Induction handles all later entries.

Put \(T_j=1-\sum_{i=4}^j R_i\). By the triangle inequality,
\begin{equation}\label{eq:remainder}
      N(1)\ge q^d M T_d .
\end{equation}
Only two evaluations are needed. Iteration gives
\[
       T_8=\frac{19781}{21760}>\frac45,\qquad
       T_{51}=\frac{75744441741620292828511963059}
                  {6734393813712468695451235778560}>\frac1{100}.
\]
To check the arithmetic, start the last sum in \eqn{majorant} at \(R_0\) for \(j=5\), then add \(R_{j-4}\) after each step. The file \texttt{checks/check\_mass.py} also computes these fractions exactly.

Since \(T_j\) decreases and \(q^d/(q+1)\) increases with \(q\), \eqn{mass} and \eqn{remainder} give
\[
 \lambda>\frac{q^d}{q+1}T_d>
 \begin{cases}
   \dfrac45\cdot\dfrac{5^5}{6} & d=5,\ q\ge5,\\[4pt]
   \dfrac45\cdot\dfrac{4^6}{5} & 6\le d\le8,\\[4pt]
   \dfrac1{100}\cdot\dfrac{4^9}{5} & 9\le d\le51 .
 \end{cases}
\]
All three bounds exceed 300. Together with the four-unit quintic this proves \(\lambda\ge301\) through degree~51.

\Needspace{10\baselineskip}
\section{Counting from both ends in degree 52 and above}\label{sec:positions}

At degree 52 the lower bound in \eqn{remainder} becomes negative. By then \eqn{divide} locates enough lighter labels if we count from both ends. A weight such as \(1-a\) can occur at both ends and still give two labels. We need only check how far the two lists of positions can overlap.

Use \(y=t\) on the left and \(y=s\) on the right. From each end take the distances
\begin{equation}\label{eq:basic}
       jy,\ jy+r\quad(1\le j\le d-1),\qquad
       jy+2r\quad(2\le j\le d-2).
\end{equation}
Section~\ref{sec:values} gives the first two positions for each \(j\). At offset \(2r\) the coefficient of \((-a)^j\) is positive by \eqn{q2r}, since \(c_{2r}=1\) if \(2r\) is a unit, and likewise from the right. The degree may reach \(j+1\) but no higher, since \(2r<2y\). This explains the cutoff \(j=d-2\). Each weight is again irrational and strictly between zero and one.

The offsets \(0,r,2r\) have distinct residues modulo \(y\), since \(y>r\) and \(y\ne2r\). Thus each list has \(2(d-1)+d-3\) distinct distances. Its largest is \((d-1)y+r\), since \((d-2)y+2r<(d-1)y+r\).

For the lists to meet, a left and a right distance must add to \(n=\deg B\). The two largest distances sum to \((d-1)m+2r\). In fact
\[
                  n=(d-1)m+L,\qquad L=\deg H\ge2r .
\]
The equality follows from \(AB=NH\) and \(\deg N=dm\). Since \(t>r\), \(N\) begins with \(1+dx^r\). Thus \(H_r=c_r-d=1-d<0\). At the other end \(N^*\) also begins with \(1+dx^r\), since \(s>r\). Below \(r\), the coefficients of \(H^*\) therefore agree with the binary coefficients of \(C^*\). The negative coefficient \(H_r\) must lie at distance \(L-r\ge r\) from that end.

\begin{proof}[Conclusion of the proof of Corollary~\ref{cor:partner}]
Only the two largest distances can represent a common label. Thus for \(d\ge52\),
\[
                \lambda\ge2\big(2(d-1)+d-3\big)-1=6d-11\ge301.
\]
Section~\ref{sec:mass} gives the same lower bound through degree 51. The two endpoints of the second die are units, bringing the total to at least 303 labels. Section~\ref{sec:values} gives the eleven distinct probabilities below the maximum.
\end{proof}

\Needspace{24\baselineskip}
\section{Why the first totals can be misleading}\label{sec:example}

Return to the units \(0,9,20,29\) and the lighter label \(8\). For any \(0<a\le1/2\) set \(A=1+a x^8+x^9+x^{20}+x^{29}\). We exhibit a second die for which the coefficients of \(AB\) are binary through degree \(37\). This includes all four totals \(8,17,28,37\) used for the row sums in Lemma~\ref{lem:chain}.

Write \(L_j=\sum_{i=0}^j(-a)^i\). Assign the following weights to \(B\), with zero at every unlisted index. As usual the probabilities are obtained by division by the total weight.
\begin{center}
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\toprule
Indices & Weight & Indices & Weight\\
\midrule
\(0,2\)      & \(1\)         & \(26\) & \(L_3-a\)\\
\(8,10\)     & \(L_1\)       & \(32\) & \(L_4\)\\
\(16,18\)    & \(L_2\)       & \(33\) & \(a-2a^2+3a^3\)\\
\(17,19,30\) & \(a\)         & \(34\) & \(L_4-a+3a^2\)\\
\(24\)       & \(L_3\)       & \(35\) & \(2a-2a^2+3a^3\)\\
\(25,27\)    & \(a-2a^2\)    & \(36\) & \(a^2\)\\
\bottomrule
\end{tabular}
\end{center}
All entries are nonnegative. In particular \(L_3-a=1-2a+a^2(1-a)>0\). Direct multiplication gives
\[
      AB\equiv 1+x^2+\sum_{i=8}^{11}x^i+\sum_{i=16}^{20}x^i
                  +x^{22}+\sum_{i=24}^{37}x^i \pmod{x^{38}} .
\]
For example, total \(28\) receives \(a\) from unit \(9\) and \(1-a\) from unit \(20\). At \(37\) it is unit \(20\) that supplies \(a\), with \(1-a\) from unit \(29\). Each listed weight occurs in one of the tested coefficients via unit zero, so each is at most one. We can even give total \(38\) weight one by adding \(b_{38}=a-2a^2\).

The gap of length \(11\) in the diagram forces \(b_{19}=a\) by \eqn{chain}. Our choice also puts weight \(a\) at \(30\). At total \(39\) the units \(9,20,29\) therefore supply
\[
             b_{30}+b_{19}+b_{10}=a+a+(1-a)=1+a .
\]
No choice of later weights can repair this particular start. Theorem~\ref{thm:end} excludes \emph{every} choice of a finite second die for these first-die labels.

\Needspace{38\baselineskip}
\section{Verification}\label{sec:checks}

The proofs use Baravelli's trinomial theorem for the two-unit case. All arguments for three or more units are given above. The accompanying \href{https://github.com/twinheterodox/combinatorics-and-probability/blob/main/letac-one-lighter-label/output/pdf/letac-one-lighter-label-checks-v1.zip?raw=true}{version~1 verification archive} provides finite checks of the calculations. Extract the archive and run \mbox{\texttt{python3 checks/verify.py}} from the directory containing \texttt{checks/}. Only the Python standard library is needed.

The programs compare two computations of the coordinates in \eqn{coords} and \eqn{extra}, check \eqn{cancel} on 10,520 inputs and test the end-gap count on 448,560 configurations. They test the eleventh value in Section~\ref{sec:values} on 8,692 inputs, including 184 comparisons between cubics with the same leading coefficient. For Section~\ref{sec:mass} they check 546 instances of \eqn{filtered} and compute the recurrence in two ways. They test the positions in Section~\ref{sec:positions} on 54,288 choices of \(r,t,s,d\) and multiply the example in Section~\ref{sec:example} symbolically over \(\Z[a]\). The accompanying guide specifies the hypotheses used in each test.

An AI auditor who contributed several arguments in Sections~\ref{sec:values}--\ref{sec:positions} reviewed the mathematics and exposition of the December 17, 2026 revision establishing the 303-label bound. The auditor also checked Baravelli's trinomial proof and independently reproduced all 41 numerical checks using separate code.


\begin{thebibliography}{9}
\small\raggedright
\setlength{\itemsep}{3pt}
\bibitem{baravelli}
A.~Baravelli, The unfair 0--1 polynomial conjecture for trinomial factors (2026).
\href{https://hexagonmath.org/2611.00674v3}{Hexagon 2611.00674v3}.

\bibitem{filaseta}
M.~Filaseta, On the factorization of polynomials with small Euclidean norm,
in \emph{Number Theory in Progress}, vol.~1, de Gruyter, 1999,
\href{https://doi.org/10.1515/9783110285581.143}{143--163}.
\href{https://people.math.sc.edu/filaseta/papers/factorpaper.pdf}{Author's version}.

\bibitem{ghidelli}
L.~Ghidelli, Progress on the unfair 0--1-polynomials conjecture using linear recurrences and numerical analysis (2022).
\href{https://arxiv.org/abs/2209.09843v1}{arXiv:2209.09843v1}.

\bibitem{long-four}
C.~D.~Long, \href{https://github.com/octonion/unfair_dice/blob/main/research/support/four_term_unfair_dice_theorem.md}{A computer-assisted proof for an asymmetric four-term unfair-dice family}, research note, December 7, 2026.

\bibitem{long-rows}
C.~D.~Long, \href{https://github.com/octonion/unfair_dice/blob/main/research/support/gq_forced_rows_lemma.md}{A structural continuation: three forced blocks for an arbitrary geometric sum}, research note, December 7, 2026.

\bibitem{long-two}
C.~D.~Long, \href{https://github.com/octonion/unfair_dice/blob/main/research/arithmetic/two_papers.md}{Two unfair-dice papers: comparison and further deductions}, research addendum, December 7, 2026.

\bibitem{eight}
twinheterodox, Any counterexample to Letac's dice conjecture has at least eight labels of submaximal probability (2026).
\href{https://hexagonmath.org/2612.00708v1}{Hexagon 2612.00708v1}.

\bibitem{values}
twinheterodox, If two unfair dice give equally likely sums, one die must assign at least three different probabilities to its numbers (2026).
\href{https://hexagonmath.org/2612.00755v1}{Hexagon 2612.00755v1}.
\end{thebibliography}
\end{document}